\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,txfonts,indentfirst,needspace}
\usepackage[a4paper,textwidth=15cm,textheight=24.129cm,headheight=15pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{RGB}{17,67,122}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,hyperfootnotes=false,linktoc=all,
pdftitle={Exceptional orthogonal projections and finite projection lists},
pdfauthor={Ziming Wang}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathcal H}
\newcommand{\dd}{\dim_{\mathrm H}}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\LL}{\mathcal L}
\newcommand{\lowdim}{\underline{\dim}_{\mathrm H}}

\numberwithin{equation}{section}
\newcommand{\Fam}{\mathcal F}
\newcommand{\Mat}{\mathcal M}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\spt}{\operatorname{supp}}
\allowdisplaybreaks[2]\emergencystretch=1em
\title{\bfseries Exceptional orthogonal projections\\and finite projection lists}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\vspace{-0.8cm}
\thispagestyle{plain}
\begingroup
\renewcommand*\thefootnote{}
\endgroup
\begin{abstract}
Assuming the finite information inequality of Peng and Wu \cite[(2)]{PW},
we prove the exceptional projection formula conjectured by Cholak, Cs\"ornyei,
Lutz, Lutz, Mayordomo and Stull \cite[Conjecture~1.5]{Cholak} for analytic
sets in all dimensions and ranks. The upper bound extends to the lower
Hausdorff dimension of projected measures. We also determine how many dyadic
cells a projection needs to capture a subexponential fraction of the mass.
The answer can jump when the strict dimension threshold is replaced by a
non-strict one. At each fixed ambient and set dimension, a single compact
set attains both bounds for all ranks and thresholds. Without the information
inequality, we prove the formula in four
ranges, including all projections of rank or corank two.
\end{abstract}
\begingroup
\footnotesize
\linespread{0.91}\selectfont
\let\origaddspace\addvspace
\renewcommand{\addvspace}[1]{\origaddspace{1pt}}
\tableofcontents
\endgroup

\section{Introduction}
\subsection{Background and motivation}
For an analytic set $E\subseteq\R^n$ of Hausdorff dimension $a$, the
Marstrand--Mattila theorem gives $\dd\pi_V E=\min(a,k)$ for almost every
$V\in G(n,k)$ \cite{Mat75}. Here $\pi_V$ denotes orthogonal projection onto
the linear $k$-plane $V$, and $\dd$ denotes Hausdorff dimension. How large
can the family of projections with image dimension below $s$ be? Write
$$
E_s^{(k)}(E)=\{V\in G(n,k):\dd\pi_V E<s\},\quad
T_{n,k}(a,s)=\sup_{\dd E=a}\dd E_s^{(k)}(E).
$$
The supremum runs over analytic sets, and $\dd\varnothing=0$. Write $d=n-k$.
Since $E\subseteq\pi_VE+V^\perp$ and a product with $\R^d$ adds $d$ to
Hausdorff dimension, every image has dimension at least $\max(0,a-d)$.
We therefore work in the range
\begin{equation}\label{eq:range}
1\le k<n,\quad 0<a<n,\quad
c:=\max(0,a-d)<s\le b:=\min(a,k).
\end{equation}
There is no admissible $s$ when $a=n$. For $n=2$, Ren and Wang
\cite[Theorem~1.2]{RW} proved the upper bound $\max(0,2s-a)$.
In higher dimensions Gan \cite{Gan} obtained bounds using the ranks of
projections on test subspaces. Cholak, Cs\"ornyei, Lutz, Lutz, Mayordomo
and Stull \cite{Cholak} proposed a formula with two integer parameters.
With $\{x\}=x-\lfloor x\rfloor$ it reads
\begin{align}
r&=1+\lfloor a-s\rfloor,\quad \ell=1+\lfloor k-s\rfloor,\nonumber\\
S(a,s)&=kd-r\ell+\max(0,1-\{a-s\}-\{k-s\}).
\label{eq:S}
\end{align}
The identity $\{k-s\}=\lceil s\rceil-s$ shows that this agrees with
\cite[Definition~1.2]{Cholak}, also at integral thresholds. We use the numbering
of arXiv:2411.04959v3 for that paper. Its Theorem~1.4 gives $T_{n,k}(a,s)\ge S(a,s)$
for all the parameters in \eqref{eq:range}, with equality for $k=1$ and $d=1$.
Its Conjecture~1.5 asks for equality at all ranks.

There is a related question at a single scale. Given a distribution of points
and a distribution of planes, allow a separate list of small cubes in each
target plane. How short can the lists be if the projection lands in a listed
cube with appreciable probability? Bright, Ren and Wang
\cite[Theorem~15 and Remark~16]{BRW} obtained a robust discretized projection
estimate for hyperplanes whose normals satisfy a quantitative nonconcentration
condition. In their formulation the condition follows from a Frostman exponent
greater than $n-2$. For a different family, $(x,y)\mapsto x+ty$ with vector
inputs and scalar $t$, Peng and Wu \cite[Corollary on p.~2]{PWline} proved sharp
exceptional parameter bounds and constructed one compact example for all
thresholds. We allow the slope to vary over the full matrix space. We impose
only upper bounds on the masses of dyadic cubes at the scales in question.

\subsection{Main results}

\begin{theorem}\label{thm:main}
Assume the finite information inequality \eqref{eq:PW} of Peng and Wu.
For every choice of parameters in \eqref{eq:range},
\begin{equation}\label{eq:sharp}
T_{n,k}(a,s)=S(a,s).
\end{equation}
\end{theorem}

The hypothesis in Theorem~\ref{thm:main} is the finite statement in the
preprint \cite[Section~2]{PW}. We reproduce its precise formulation in
Section~\ref{sec:PW} and take it as an assumption throughout the first
argument. A point on an affine plane is sampled from a distribution that
may depend on all its coefficients. This freedom is essential when we
condition on a successful projection.

The measure version concerns the dimension of sets of positive mass.
For a finite nonzero Borel measure $\mu$ on $\R^n$ write
$$
\lowdim\mu=\inf\{\dd F:F\text{ Borel},\ \mu(F)>0\},\quad
E_s^{(k)}(\mu)=\{V\in G(n,k):\lowdim(\pi_V)_*\mu<s\}.
$$

\begin{theorem}\label{thm:universal}
Under the same input, if $\lowdim\mu\ge a$, then
$\dd E_s^{(k)}(\mu)\le S(a,s)$. For fixed $n,a$ with $0<a<n$
there is a compact $K\subseteq[0,1]^n$ and a probability $\mu$
supported on $K$ such that
$$
0<\HH^a(K)<\infty,\quad
\mu(B(x,\rho))\le C_n\rho^a,\quad
\dd E_s^{(k)}(K)=\dd E_s^{(k)}(\mu)=S(a,s)
$$
simultaneously for every $k,s$ in \eqref{eq:range}.
The construction giving both lower bounds is independent of
\eqref{eq:PW} and will also give the non-strict thresholds in
Theorem~\ref{thm:closed}.
\end{theorem}

The distinction between strict and non-strict thresholds already appears
for $n=6$ and $a=k=3$. Formula \eqref{eq:S} gives $5,11/2,6$ at $s=3/2,7/4,2$,
respectively. At $s=2$ the corresponding non-strict value is $8$. The same
value $8$ occurs at finite resolution in Theorem~\ref{thm:finite}.

We give a second argument based on Fourier estimates for families of planes.
Write $D=kd$, $S_{n,k}(a,s)=S(a,s)$ and
\begin{equation}\label{eq:params}
\gamma=\max(0,1-\{a-s\}-\{k-s\}),\quad S(a,s)=D-r\ell+\gamma .
\end{equation}
Here $r$ and $\ell$ are as in \eqref{eq:S}, with $1\le r\le d$
and $1\le\ell\le k$.

\begin{theorem}[Without the finite information hypothesis]\label{thm:four}
Under \eqref{eq:range} we have
\begin{equation}\label{eq:upper}
T_{n,k}(a,s)\le D-r-\ell+1+\gamma
= D-\min\{r+\ell-1,a+k-2s\}.
\end{equation}
Moreover,
\begin{equation}\label{eq:exact}
T_{n,k}(a,s)=D-r\ell+\gamma
\quad\text{if } r=1,\ \ell=1,\ r=d\ \text{or }\ell=k .
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:two}
If $k=2$ or $n-k=2$, formula \eqref{eq:exact} holds for every pair
$(a,s)$ satisfying \eqref{eq:range}. In particular
$T_{4,2}(2,3/2)=3$.
\end{corollary}

Indeed, either $\ell=1$ or $\ell=k$ when $k=2$, and either $r=1$ or $r=d$
when $d=2$. For $(n,k,a,s)=(4,2,2,3/2)$ one has $r=\ell=1$ and $\gamma=0$.
The difference between the right sides of \eqref{eq:upper} and \eqref{eq:exact}
is $(r-1)(\ell-1)$. After the two further cases $r=d$ and $\ell=k$,
the only parameters left by this proof satisfy $2\le r<d$ and
$2\le\ell<k$, so $n\ge6$.

For comparison, consider Gan's Brascamp--Lieb estimate \cite{Gan} for
$n=4$, $k=2$ and exceptional dimension parameter $3$. The locus where
projection of a fixed $j$-plane has rank at most $m$ has dimension
$4-(2-m)(j-m)$ in the feasible range. Indeed, one can choose a $(j-m)$-plane
in the kernel inside the test space and extend it to the two-dimensional
kernel. The two choices contribute $m(j-m)$ and $2(2-j+m)$ dimensions.
At rank exactly $m$ the first choice is unique. Taking the least $m$ for
which the dimension exceeds $3$ gives $0,1,2,2,2$ for $j=0,1,2,3,4$.
Hence at $a=2$ the threshold in that estimate is
$$
\sup_{1\le p\le\infty}\min\{2/p,2-2/p\}=1 .
$$
The corollary reaches $3/2$ at the same exceptional dimension and gives
equality there.

A small projected image need not give a uniform lower bound for the
dimensions of individual fibers. To obtain the two mass estimates needed
in \eqref{eq:PW}, we minimize the growth rate of the lists. Concentration
of the intercepts would give shorter lists at a coarser scale. Concentration
inside a fiber would give shorter lists after rescaling a point cube. In
the latter argument the conditional point distribution may have a large
Frostman constant. We show that the reduction in list size accounts for
the full cost of removing this constant.

\subsection{Organization}
Section~\ref{sec:finite} formulates the list problem and states the information
hypothesis. Sections~\ref{sec:selection} and~\ref{sec:entropy} establish the
two mass estimates and compute the critical exponent. Section~\ref{sec:grids}
gives sharp examples and an entropy consequence. Section~\ref{sec:sets}
passes from finite lists to projected measures and analytic sets.
Section~\ref{sec:one} constructs the simultaneous extremizer. The independent
argument starts with two Fourier estimates in Sections~\ref{sec:charts}
and~\ref{sec:flags}. Section~\ref{sec:induction} proves \eqref{eq:upper}
from the planar theorem. Section~\ref{sec:unions} applies Gan's theorem on
unions of affine planes \cite{GanUnion} to finish Theorem~\ref{thm:four}.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item When the rank is understood, write $E_s(A)=E_s^{(k)}(A)$.
A probability is $a$-Frostman if every ball of radius $r$ has mass
at most $Cr^a$ for a fixed $C$. The corresponding dyadic cube bounds
are equivalent up to dimensional constants.
\item Write $A\lesssim B$ if $A\le CB$ for a fixed constant, and $A\sim B$ if
$A\lesssim B$ and $B\lesssim A$. In the finite problem constants may depend
on the fixed chart and exponents. Write $x_+=\max(0,x)$ and use binary
logarithms for entropies and growth rates.
\item The measure on a Grassmannian or a sphere is the rotation invariant
probability measure. We use the metric $\|\pi_V-\pi_{V'}\|$ on a Grassmannian.
On a fixed subspace $W$, the notation $G(W,j)$ refers to its linear $j$-planes.
\item Matrix spaces have the Frobenius norm and inner product
$\langle X,Y\rangle=\tr(X^\top Y)$. An implicit constant in $\lesssim$ may
depend on the dimensions, energy exponents and fixed cutoffs, but is independent
of the scale of an annulus or a smoothing parameter.
\item For a compactly supported finite positive measure $\mu$ on $\R^M$,
write $\widehat\mu(\xi)=\int e^{-2\pi i\langle x,\xi\rangle}\,d\mu(x)$.
For $0<\sigma<M$ its Riesz energy is
\begin{equation}\label{eq:energy}
I_\sigma(\mu)=\iint |x-y|^{-\sigma}\,d\mu(x)\,d\mu(y)
=c_{M,\sigma}\int|\widehat\mu(\xi)|^2|\xi|^{\sigma-M}\,d\xi .
\end{equation}
We use the energy identity and Frostman's lemma as in
\cite{Mat95,Mat15}. On a compact set of dimension greater than $\sigma$,
a Frostman probability of exponent strictly greater than $\sigma$ has finite
$\sigma$-energy. Conversely a nonzero finite measure of finite
$\sigma$-energy has support of dimension at least $\sigma$.
\end{itemize}

\section{The finite problem}\label{sec:finite}
\subsection{Cells and the critical list size}
For $i\ge0$ let $[z]_i=2^{-i}\lfloor 2^i z\rfloor$, coordinate by coordinate.
This is the lower corner of the half-open dyadic cube containing $z$. A law
has \emph{exponent $u$ through depth $N$ with constant $C$} if
$$
\PP\{[Z]_i=q\}\le C2^{-ui}\quad(0\le i\le N)
$$
for every label $q$, where $Z$ has that law. A sequence of constants $C_N\ge1$
is subexponential if $\log C_N=o(N)$. Unless stated otherwise, the random
variables in the finite problem have finite support. We allow real coordinates
and arbitrary probabilities.

Take a point $Z=(X,Y)\in[0,1)^d\times[0,1)^k$ and a matrix
$B\in[-L,L]^{k\times d}$, with any fixed $L\ge1$. Write
$$
P_B Z=Y-BX,\quad b_N=[P_B Z]_N .
$$
The letter $b$ without a subscript continues to denote $\min(a,k)$.
For each possible $B$ choose a set $\LL(B)$ of depth-$N$ labels in $\R^k$.
The event $b_N\in\LL(B)$ is called a success. The one-parameter list bound
of Peng and Wu \cite[Section~8, (L)]{PWline} concerns the maps
$(x,y)\mapsto x+ty$ with $t$ scalar. In particular it applies to the planar
case here. Our parameter space has $kd$ coordinates. The entries of
the random matrix need not be independent.

Fix $t\in[0,kd]$. Call $v$ feasible if at some sequence of depths $N\to\infty$
there exist independent $Z$ and $B$, with respective exponents $a$ and $t$
through depth $N$ and subexponential constants, such that
\begin{equation}\label{eq:success}
\sup_B |\LL(B)|\le2^{vN+o(N)},\quad
\PP\{b_N\in\LL(B)\}\ge2^{-o(N)}.
\end{equation}
The laws and lists may vary with $N$. Write $\sigma(a,t)$ for the infimum
of the feasible exponents, with $L$ fixed. A diagonal sequence realizes this
infimum whenever it is finite. For the $j$th exponent in a sequence tending
to the infimum, choose a depth greater than all preceding depths at which
the logarithmic losses in both mass bounds and both parts of \eqref{eq:success}
are at most $N/j$.

For $c\le v<b$ put
\begin{align}
H&=\lceil a-v\rceil,\quad \xi=a-v-H+1,\quad
j=\lfloor v\rfloor,\quad \theta=v-j,\nonumber\\
R(a,v)&=kd-H(k-j)+\max(0,\theta-\xi).
\label{eq:R}
\end{align}
Set $R(a,b)=kd$.
The endpoint conventions in \eqref{eq:S} and \eqref{eq:R} are significant.
Between successive breaks of the integer parts, $S(a,\cdot)$ is nondecreasing.
Its value at a break is its left limit. Crossing a break to the right
decreases $r\ell$ by at least one, whereas the last term in \eqref{eq:S}
can decrease by at most one. Thus $S(a,\cdot)$ is nondecreasing throughout.
Immediately to the right of $v$ the integers $r,\ell$ are $H,k-j$ and
the fractional parts tend to $\xi,1-\theta$, even if $a-v$ or $v$ is an
integer. It follows that
$$
R(a,v)=\lim_{s\downarrow v}S(a,s)\quad(c\le v<b),\quad
S(a,s)=\sup_{c\le v<s} R(a,v)\quad(c<s\le b).
$$
In particular $R$ is nondecreasing and right continuous. For $n=6$ and
$a=k=3$, $R(3,2)=8$ while $S(3,2)=6$.

\begin{theorem}\label{thm:finite}
Assume \eqref{eq:PW}. Then
\begin{equation}\label{eq:inverse}
\sigma(a,t)=\min\{v\in[c,b]:t\le R(a,v)\}.
\end{equation}
For $c\le v<b$ and $t>R(a,v)$ there is an $\epsilon>0$ with the
following property for all sufficiently large $N$. If $Z$ and $B$
are independent with respective exponents $a$ and $t$ through depth
$N$ and constants at most $2^{\epsilon N}$, then lists of size at most
$2^{(v+\epsilon)N}$ give success probability at most $2^{-\epsilon N}$.
For $t\le R(a,v)$
there are examples with bounded constants, list size $O(2^{vN})$
and success probability one. The examples require no information
inequality.
\end{theorem}

For fixed $B$, one depth-$N$ output cell has preimage in the point box
covered by $O_{n,L}(2^{dN})$ point cells. Indeed, after fixing $[X]_N$
there are boundedly many choices for $[Y]_N$. Thus lists of size
$2^{vN+o(N)}$ have success probability at most
$2^{(v+d-a)N+o(N)}$. Since a successful list is nonempty, $\sigma\ge c$.
Conversely, choose full uniform grids in the slope coordinates and use
$\lfloor a\rfloor$ full grids and one equally spaced grid of cardinality
$\lceil2^{\{a\}N}\rceil$ for the point, fixing the remaining coordinates.
This realizes $\sigma\le b$, since one can list all occupied output cells
or cover the bounded output box. Finally, once \eqref{eq:inverse} is proved,
a failure of the exponential estimate with $\epsilon=1/j$ at successively
larger depths would make the corresponding $v$ feasible. Monotonicity and
right continuity of $R$ exclude this when $t>R(a,v)$.

\subsection{The finite information input}\label{sec:PW}
Write $\mathrm H$ for Shannon entropy and $\mathrm I$ for mutual information.
We use the following statement from Peng and Wu \cite[pp.~1--3, (1)--(2)]{PW}.
Their $m$ and $k$ are our $k$ and $d$, respectively. For $0<h\le d$ and
$0\le u\le k(d+1)$ set
$$
H=\lceil h\rceil,\quad \xi=h-H+1,\quad
w=(u-k(d-H))_+ .
$$
Write $w=(H+1)i+z$ with $i\in\{0,\ldots,k-1\}$ and $0\le z\le H+1$, and define
$$
D_{k,d}(h,u)=i+\min\{z,(\xi+z)/2,1\}.
$$
The two choices at an internal endpoint agree. Let $M$ be a
$k\times(d+1)$ random matrix with exponent $u$, and conditional
on each input let $X\in\R^d$ have exponent $h$, both through depth
$N$. Assume uniform subexponential constants and fixed bounded
supports. For $w(X)=(1,X)^{\mathsf t}$ in column notation,
the input we use is
\begin{equation}\label{eq:PW}
\mathrm I\left(M;([X]_N,[M w(X)]_N)\right)
\ge N D_{k,d}(h,u)-o(N).
\end{equation}
We assume this bound along every sequence of depths tending to infinity.
For every value of $M$ of positive mass the conditional
mark bound must hold with the same subexponential constant. Subject to that
restriction the conditional law may depend on the exact value of $M$.
Peng and Wu's argument for \eqref{eq:PW} uses the planar incidence theorem
of Ren and Wang \cite[Theorem~4.1]{RW} and the three-dimensional tube
estimate of Wang and Zahl \cite[Corollary~1.10]{WZ}. We use \eqref{eq:PW}
directly. The lower bound for the dimension of a set meeting a family of
flats in \cite[Theorem~1]{PW} alone would give no such finite estimate.

\section{Regularity at the minimum}\label{sec:selection}
\subsection{Reducing a mass constant}
Restricting the point law to a small cube can increase its mass constant
by an exponential factor. We adapt the translation argument of
\cite[Section~5.2]{PW}. The cost in the number of projected cells is
linear in the original constant.

\begin{lemma}\label{lem:translate}
Let $\rho$ be a finitely supported probability on $[0,1)^n$ of
exponent $a$ through depth $m$ with constant $C\ge1$. It can be
replaced by a probability of the same exponent through depth $m$
with constant $O_n((1+m)^2)$. For every family of projected lists
at depth $m$ we can enlarge the list sizes by a factor at most
$2^{k+1}C$ while preserving at least the original probability
of success at each fixed slope.
\end{lemma}

\begin{proof}
Choose $J=\lceil C\rceil$ independent uniform vectors $z_1,\ldots,z_J$
in $[0,1)^n$ and let $\rho_{\rm mix}$ be the equally weighted mixture of
the images $\rho_j$ of $\rho$ under $z\mapsto(z+z_j)/2$. For a fixed
depth-$i$ cell $Q$, the preimage under any one map meets at most $3^n$
cells of depth $i$, and for each fixed $z$ the probability of landing in
$Q$ is at most $2^n2^{-ni}$. Hence
$$
T_j=\frac{\rho_j(Q)}{J2^{-ai}}\le 3^n,\quad
\sum_{j=1}^J\E T_j\le 2^n2^{-(n-a)i}.
$$
On $[0,3^n]$ we have $e^x\le 1+C_nx$. Independence gives
$\E\exp(\sum_j T_j)\le \exp(C'_n)$, so
$$
\PP\{\rho_{\rm mix}(Q)>A(1+m)^2 2^{-ai}\}
\le \exp(C'_n-A(1+m)^2).
$$
There are $O_n(2^{nm})$ cells to test, including all the coarser levels.
Choose $A=A(n)$ large enough for the sum of failure probabilities to be
less than one and fix a successful choice of translations. For every
$B$ the new output is $(P_BZ+P_Bz_j)/2$. Each original list entry therefore
gives at most $2^k$ new entries per translation. Their union has size at
most $2^k J$ times the original size and captures at least the original mass
for each $B$. The choice of translations is common to all slopes.
\end{proof}

\subsection{Two bounds along a minimizing sequence}
Fix a sequence attaining $\sigma=\sigma(a,t)<b$. Then $h=a-\sigma$ lies
in $(0,d]$. Denote by $\PP$ the product law of the point and the slope,
by $\mu$ its point marginal, and by $\PP_*$ the conditional law given success.
We evaluate conditional masses only at values of positive probability.
For instance, $\PP_*([b_N]_i\mid B)$ is the mass that the conditional
law given $B$ assigns to the realized coarse intercept cell.

\begin{lemma}\label{lem:both}
For each fixed $\epsilon>0$, with $\PP_*$-probability $1-o(1)$,
simultaneously for $0\le i\le N$,
\begin{align}
\PP_*\left([b_N]_i\mid B\right)&\le 2^{-\sigma i+\epsilon N},
\label{eq:intercept}\\
\PP_*\left([Z]_i\mid B,b_N\right)&\le 2^{-hi+\epsilon N}.
\label{eq:mark}
\end{align}
\end{lemma}

\begin{proof}
Suppose the first estimate fails at some depth with probability bounded
away from zero along a subsequence. One depth $i=i(N)$ then accounts for
at least a constant times $(N+1)^{-1}$ of the conditional probability.
Multiplying by the probability of success gives original probability
at least $2^{-o(N)}$ for success and failure of \eqref{eq:intercept} at $i$.
For each slope with positive conditional mass list all offending depth-$i$
cells, using the empty list at other slopes. Their number is at most
$2^{\sigma i-\epsilon N}$. A nonempty list forces $\sigma>0$ and
$i\ge\epsilon N/\sigma$. Since $[b_N]_i=[P_BZ]_i$, the original independent
laws now meet \eqref{eq:success} at depth $i$ with exponent at most
$\sigma-\epsilon$. All subexponential bounds remain so at this depth.
This contradicts the definition of $\sigma$.

For \eqref{eq:mark} suppose again that at some depth $i$ the
violation together with success has original probability at least
$2^{-o(N)}$. For each depth-$i$ point cell $Q$ define a sublist
$$
\LL_Q(B)=\{u\in\LL(B):\PP_*(Z\in Q\mid B,b_N=u)>2^{-hi+\epsilon N}\},
$$
omitting undefined conditionings. For each fixed $B,u$ there are
at most $2^{hi-\epsilon N}$ possible cells $Q$. Hence for each $B$,
\begin{equation}\label{eq:countlists}
\sum_Q|\LL_Q(B)|\le 2^{\sigma N+hi-\epsilon N+o(N)}.
\end{equation}

Write $m=N-i$ and let $C_N$ be the exponent constant for $\mu$.
Conditioning $\mu$ on a cell $Q$ of positive mass and rescaling it to
the unit cube gives exponent $a$ through depth $m$ with constant
$$
C_Q=\frac{C_N 2^{-ai}}{\mu(Q)}\ge1 .
$$
Multiplying \eqref{eq:countlists} by $C_N 2^{-ai}$ gives
\begin{equation}\label{eq:budget}
\sum_{\mu(Q)>0}\mu(Q)C_Q|\LL_Q(B)|
\le 2^{\sigma m-\epsilon N+o(N)} .
\end{equation}
The factor $1/\mu(Q)$ has canceled in this sum, which is taken with
respect to the original point marginal. For each $B$ empty the sublists
for which $C_Q|\LL_Q(B)|>2^{\sigma m-\epsilon N/2}$. By \eqref{eq:budget}
the total $\mu$-mass of the discarded cubes is at most
$2^{-\epsilon N/2+o(N)}$. Independence bounds the original joint loss by
the same quantity. Thus the remaining successes counted by the sublists
still have probability at least $2^{-o(N)}$.

Average over $Q$ with weights $\mu(Q)$ and fix a positive mass cube where
the success probability is at least this large. The conditional point
law is independent of the unchanged slope law. Some sublist is nonempty,
so $1\le C_Q\le 2^{\sigma m-\epsilon N/2}$. In particular $\sigma>0$
and $m\ge\epsilon N/(2\sigma)$.

Subtract the corner of $Q$ and dilate the point by $2^i$. At each
slope subtract the projection of the same corner from each surviving
output cell and dilate by $2^i$. The result is covered by a bounded
number of depth-$m$ cells per entry. Apply Lemma~\ref{lem:translate}
to the rescaled law. Although $C_Q$ need not be subexponential, the size
of each resulting list is bounded by
$$
O_k(C_Q|\LL_Q(B)|)=O_k(2^{\sigma m-\epsilon N/2}).
$$
The point law now has a polynomial constant, and the slope law has a
subexponential constant at depth $m$. The success probability is still
at least $2^{-o(m)}$, contradicting minimality since $N\ge m$.
\end{proof}

\section{The information comparison}\label{sec:entropy}
\subsection{Passing to affine parameters}
By a diagonal choice take $\epsilon_N\downarrow0$ in Lemma~\ref{lem:both}
so that the two bounds hold at every depth outside a set of $\PP_*$-mass
$o(1)$. Delete this set. On each fiber $(B,b_N)$ compare the surviving
mass with its original $\PP_*$-mass, deleting the whole fiber if less
than half remains. The total mass of such fibers is at most twice the
first loss. Normalize to obtain $\PP'$. Equivalently, $\PP'$ is $\PP$
conditioned on an event of probability at least $2^{-o(N)}$.

Take $M=(b_N,B)$ with the intercept as first column. For a fixed
depth-$i$ slope cell the $\PP_*$-mass is at most $2^{-ti+o(N)}$
by \eqref{eq:success}. Given an exact slope, every intercept cell with
a surviving sample has conditional $\PP_*$-mass at most $2^{-\sigma i+o(N)}$
by \eqref{eq:intercept}. Integrating over the slope cell and normalizing
gives mass at most $2^{-(t+\sigma)i+o(N)}$ for each matrix cell.
This verifies the first hypothesis with $u=t+\sigma\le k(d+1)$.

On every retained fiber the conditional law under $\PP'$ gives each
depth-$i$ point cell mass at most $2\cdot2^{-hi+o(N)}$, by \eqref{eq:mark}
and the half-mass cutoff. Since
$$
Y=BX+b_N+O_k(2^{-N}),
$$
fixing $[X]_i$ leaves $O_{n,L}(1)$ choices for $[Y]_i$ on a fixed fiber.
Thus the conditional exponent of $X$ is $h$, with a common subexponential
constant for all retained $M$.

\subsection{The numerical inverse}
For $W=([X]_N,[BX+b_N]_N)$ the second component lies in one of a bounded
number of cells once $Z$ is given. All entropies below refer to $\PP'$.
Writing $D_{\rm KL}$ for relative entropy and $A$ for the retained event,
the product structure of $\PP$ gives
$$
\begin{aligned}
\log(1/\PP(A))&=D_{\rm KL}(\PP'\Vert\PP)\\
&=\mathrm I(B;Z)+D_{\rm KL}(\PP'_B\Vert\PP_B)
+D_{\rm KL}(\PP'_Z\Vert\PP_Z)=o(N).
\end{aligned}
$$
Both marginal terms are nonnegative. The chain rule and the size of the
list at each slope therefore give
\begin{align*}
\mathrm I(M;W)&\le \mathrm I(M;Z)+\mathrm H(W\mid Z)\\
&\le \mathrm I(B;Z)+\mathrm H(b_N\mid B)+O(1)
\le\sigma N+o(N).
\end{align*}
Combining with \eqref{eq:PW} proves
\begin{equation}\label{eq:key}
D_{k,d}(a-\sigma,t+\sigma)\le\sigma .
\end{equation}
In particular the intercept contributes to the input exponent
although we never assumed independence of intercept and slope.

Take the parameters $H,\xi,j,\theta$ in \eqref{eq:R} at $v=\sigma$.
On a single piece of the function in Section~\ref{sec:PW}, for
$0\le\theta<1$, one has
$$
\min\{z,(\xi+z)/2,1\}\le\theta
\quad\Longleftrightarrow\quad z\le\max(\theta,2\theta-\xi).
$$
Every preceding piece ends at a value at most $j$, and every following
piece starts at a value at least $j+1$. Since $\max(\theta,2\theta-\xi)$
is nonnegative and less than $H+1$, \eqref{eq:key} becomes
$$
(t+\sigma-k(d-H))_+\le (H+1)j+\theta+(\theta-\xi)_+.
$$
The right side is nonnegative, so we can drop the positive part on the
left. Subtracting $\sigma=j+\theta$ gives
$t\le kd-H(k-j)+(\theta-\xi)_+=R(a,\sigma)$. This includes $\theta=0$
and $\xi=1$. For $\sigma=b$ the inequality follows from $t\le kd$.
Hence $\sigma$ is at least the minimum in \eqref{eq:inverse}.

\section{Sharpness at finite depth}\label{sec:grids}
\subsection{Product grids}
Fix $c\le v<b$. For $u\in[0,1]$ a grid of exponent $u$ will mean the
uniform law on $\{i/M:0\le i<M\}$ with $M=\lceil2^{uN}\rceil$. A
depth-$i$ interval has mass at most $2^{-i}+M^{-1}\le 2\cdot 2^{-ui}$
for $i\le N$. Use independent coordinates throughout, calling the grid
of exponent one a full grid.

In $Z=(X,Y)$ use full grids on $X_1,\ldots,X_{H-1}$ and $Y_1,\ldots,Y_j$.
Apart from $X_H,Y_{j+1}$ fix the other coordinates at zero. For $B$
use full grids outside the rectangle
$\{j+1,\ldots,k\}\times\{1,\ldots,H\}$. Inside it only $B_{j+1,H}$ may
be nonzero. The first $j$ output coordinates are bounded and therefore
require at most $O_n(2^{jN})$ cells. Only the next output coordinate
can vary among the remaining ones.

If $\theta\le\xi$, keep the entire rectangle zero and use exponents
$\xi,\theta$ on $X_H,Y_{j+1}$ respectively. There are $O(2^{\theta N})$
remaining output labels for each slope.
If $\theta>\xi$, use the same grid size $M$ of exponent
$(\xi+\theta)/2$ for both coordinates and let $B_{j+1,H}$ be uniform
on the reduced fractions in $[0,1]$ of denominator at most
$Q=\lfloor 2^{(\theta-\xi)N/2}\rfloor$.
There are $\sim Q^2$ such fractions by the count in Section~\ref{sec:one},
and distinct ones are separated by at least $Q^{-2}$. The mass of a
depth-$i$ interval is $O(2^{-i}+Q^{-2})=O(2^{-(\theta-\xi)i})$.
For a slope $u/v'$ with $v'\le Q$, the extra output coordinate is
$Y_{j+1}-(u/v')X_H$. Multiplication by $Mv'$ makes it an integer of
absolute value at most $MQ$. Thus it takes $O(QM)=O(2^{\theta N})$
values. This use of rational parameters is related to
\cite[Section~8]{PWline}.

In either case the point exponents sum to $H-1+j+\xi+\theta=a$.
The slope exponents sum to $kd-H(k-j)+(\theta-\xi)_+=R(a,v)$.
At each slope $O_n(2^{vN})$ cells cover the full image. These examples
work for every $t\le R(a,v)$ because weakening the exponent preserves
the upper mass bounds. At $v=b$ the grids following Theorem~\ref{thm:finite}
suffice. This proves the reverse inequality in \eqref{eq:inverse} and
completes the proof of that theorem.

\subsection{Conditional entropy}
The same number gives the smallest asymptotic conditional entropy
rate even under a weak dependence assumption.

\begin{corollary}\label{cor:entropy}
Under \eqref{eq:PW}, suppose the marginal laws of $Z,B$ satisfy the
exponent assumptions of Section~\ref{sec:finite} and
$\mathrm I(B;Z)=o(N)$. Then
$$
\liminf_{N\to\infty}\frac{\mathrm H([P_BZ]_N\mid B)}{N}
\ge \sigma(a,t).
$$
The independent examples above attain equality.
\end{corollary}

\begin{proof}
For $0\le v<\sigma(a,t)$ list the output cells of conditional
probability at least $2^{-vN}$ for each slope. At most $2^{vN}$
labels are listed. For the product of the marginals the hit
probability $q$ is at most $2^{-\epsilon N}$ for some fixed
$\epsilon>0$ by Theorem~\ref{thm:finite}, or by the preimage count when
$v<c$. If the true hit probability is $p$ and $q>0$, the log-sum inequality
on the event and its complement gives
$$
\mathrm I(B;Z)\ge p\log(p/q)+(1-p)\log((1-p)/(1-q))
\ge p\epsilon N-1.
$$
If $q=0$ then $p=0$ by absolute continuity on the finite product space.
Thus $p=o(1)$. Every outcome outside the list contributes more than $vN$
to the conditional information content, so the conditional entropy is at
least $(1-o(1))vN$. Let $v\uparrow\sigma(a,t)$. For $\sigma=0$ use
nonnegativity. In the independent examples the support size given $B$
gives the matching upper estimate $\sigma N+O(1)$.
\end{proof}

\section{Passage to Hausdorff dimension}\label{sec:sets}
\subsection{Projected measures}
Cover $G(n,k)$ by countably many compact matrix charts. After permuting
coordinates, such a chart has
$V^\perp=\{(x,Bx):x\in\R^d\}$ with $B$ bounded. The graph parameter
and its inverse are Lipschitz on bounded charts, as the projection
formula in Section~\ref{sec:charts} shows. Since $P_B$ and $\pi_V$ are
surjective with the same kernel, their targets are linearly isomorphic
by a map carrying one output to the other. This preserves dimensions of
images and lower Hausdorff dimensions of pushforward measures.

We recall a measurability detail. For a finite nonzero Borel measure
$\mu$ the condition $\lowdim(\pi_V)_*\mu<s$ is Borel in $V$.
Indeed it is equivalent to the existence of a rational $0<u<s$
for which a positive $\mu$-measure set of $z$ satisfies
\begin{equation}\label{eq:large}
\mu\{z':|\pi_V(z'-z)|<2^{-i}\}>2^{-ui}
\quad\text{for infinitely many }i.
\end{equation}
For each $i$ the mass on the left is Borel in $(V,z)$ by integration
of a Borel indicator, and integration of the resulting limsup indicator
against $\mu$ gives a Borel test in $V$. To prove the equivalence, write
$\nu=(\pi_V)_*\mu$. The set of projected centers with infinitely many
large balls has dimension at most $u$. Indeed, for any maximum radius the
$5r$ covering lemma gives a disjoint subfamily of these balls whose
fivefold enlargements cover the set. The sum of the $u$th powers of
the enlarged diameters is at most $10^u\nu(\R^n)$. Conversely, if a set
of dimension less than $u$ has positive mass and almost every center
there eventually fails the test, a positive mass part has a common
starting depth for failure. Its restricted measure obeys a $u$-power
bound by centering at a point of that part and doubling the radius.
The mass distribution principle \cite{Mat95} contradicts its dimension.

Suppose first that $\mu$ is a probability on $[0,1)^n$ with the
$a$-power ball bound. We prove
\begin{equation}\label{eq:muupper}
\dd E_s^{(k)}(\mu)\le S(a,s).
\end{equation}
Suppose otherwise. Choose a bounded chart in which the exceptional
family has dimension greater than some $t>S(a,s)$. By countable stability
one may choose $c<s_0<s$ so that the exceptional family at $s_0$ in
that chart still has dimension greater than $t$. The Borel test above
and Frostman's lemma give a $t$-Frostman probability on a compact subset
of this smaller family of slopes. Fix $s_0<v<s$. By the right-limit
formula, $R(a,v)\le S(a,s)<t$.

For each $B$ list the depth-$N$ cells with $P_B$-image mass
at least $2^{-vN}$. These lists are defined by Borel tests and
have size at most $2^{vN}$. Theorem~\ref{thm:finite} makes the
joint hit probability exponentially small. To pass from finite to general
laws, let $f_N(B)$ be the mass hit by the list. In each depth-$N$ slope
cell of positive probability select one slope with $f_N(B)$ at least half
its average on the cell, and transfer the entire cell probability to it.
Independently collapse every occupied point cell to one representative.
Dyadic nesting preserves both upper mass bounds through depth $N$.
Because the slopes are bounded, enlarging each selected list by a fixed
number of neighbors per entry captures every success before the point
collapse. The size bound is still $O_{n,L}(2^{vN})$, and the resulting
finite hit probability is at least half the original one. This proves
the asserted exponential estimate.

The sum of the hit probabilities is finite. By Fubini and
Borel--Cantelli, for almost every slope, almost every projected
point is in cells of mass less than $2^{-vN}$ at all sufficiently
large depths. On each set with a fixed starting depth the restricted
measure satisfies a $v$-power ball bound by comparing balls to
boundedly many cells. Consequently every positive mass subset has
dimension at least $v$. This contradicts the choice of slopes
and proves \eqref{eq:muupper}. Translation, dilation and normalization
allow any compactly supported finite measure with an $a$-power bound.

Now assume only $\lowdim\mu\ge a$. If \eqref{eq:muupper} fails, choose
$s_0\in(c,s)$ with $a-s_0$ nonintegral and
$\dd E_{s_0}^{(k)}(\mu)>S(a,s)$, using a countable sequence increasing
to $s$. At this $s_0$ the function $S(\cdot,s_0)$ is continuous at $a$.
Since $S(a,s_0)\le S(a,s)$, we may fix $a'<a$ sufficiently close to $a$
that $s_0<\min(a',k)$ and $S(a',s_0)<\dd E_{s_0}^{(k)}(\mu)$.

The ambient analogue of the large-ball test with exponent $a'$ fails
eventually at almost every point. Indeed, its limsup set has dimension
at most $a'$ and hence zero mass. Partition the remaining points by
bounded boxes and a common starting depth. Each restriction has an
$a'$-power bound for all balls by recentering at a point of the piece
and increasing the radius by a factor of two. A positive mass test for
a projected measure must have positive mass for some projected restriction.
The exceptional family is therefore covered by countably many families
of dimension at most $S(a',s_0)$, a contradiction.

\subsection{Analytic sets}
Let $E$ be analytic with $\dd E=a$. For any sequence $0<a_i\uparrow a$
with $a_i<a$, take probabilities $\mu_i$ on compact subsets of $E$
satisfying $a_i$-power bounds. If $\dd E_s^{(k)}(E)>S(a,s)$, lower $s$
to $s_0$ as above so the strict gap persists and $a-s_0$ is nonintegral.
For every $i$ the compact image of the support of $\mu_i$ lies in $\pi_VE$.
Thus $E_{s_0}^{(k)}(E)\subseteq E_{s_0}^{(k)}(\mu_i)$. For large $i$,
\eqref{eq:muupper} at $(a_i,s_0)$ gives
$\dd E_{s_0}^{(k)}(E)\le S(a_i,s_0)$. Taking the limit contradicts the gap.
The lower bound of \cite[Theorem~1.4]{Cholak} completes
Theorem~\ref{thm:main}. We give an independent lower bound with one
compact set in the next section.

\section{One compact set for all projection spectra}\label{sec:one}
\subsection{Statement including non-strict thresholds}
Use $E_{\le v}^{(k)}$ for the exceptional family obtained by replacing
the strict inequality with a non-strict one. We prove a slightly
stronger form of Theorem~\ref{thm:universal}.

\begin{theorem}\label{thm:closed}
For each $n\ge2$ and $0<a<n$, one compact $K\subseteq[0,1]^n$
with $0<\HH^a(K)<\infty$ and lower box dimension $a$ satisfies
\begin{equation}\label{eq:closed}
\dd E_{\le v}^{(k)}(K)\ge R(a,v)\quad
(1\le k<n,\ c\le v\le b).
\end{equation}
It supports an $a$-Frostman probability. Under \eqref{eq:PW},
equality holds in \eqref{eq:closed}, and for every probability
$\mu$ supported on $K$ with $\lowdim\mu=a$,
$\dd E_{\le v}^{(k)}(\mu)=R(a,v)$.
\end{theorem}

Assume \eqref{eq:PW} for the upper bounds. For $v<b$ use
$E_{\le v}^{(k)}\subseteq E_s^{(k)}$ for every $s>v$ in the admissible
range and take the right limit. For $v=b$ the image of $K$ has dimension
at most $b$, so the entire Grassmannian qualifies. The lower bound for
$K$ transfers by inclusion to every probability supported on $K$.
Moreover, for $s>c$ the strict exceptional family is the increasing
union of the non-strict ones along any sequence $v\uparrow s$ with $v<s$.
The left-limit formula of Section~\ref{sec:finite} then gives the strict
conclusion. It remains to construct $K$ and its measure. This part uses
no information inequality.

\subsection{A fixed sequence of digit blocks}

For each rank $k$ use the first $d=n-k$ coordinates for $X$ and the last
$k$ for $Y$. Make a finite list of all triples $(k,H,j)$ satisfying
$$
1\le k<n,\quad 1\le H\le d,\quad 0\le j<k,\quad 0<p:=a-H+1-j<2.
$$
For each triple include two choices of digit allowances described below,
and repeat the list indefinitely. Every $v\in[c,b)$ gives a triple on
the list since $p=\xi+\theta$ in \eqref{eq:R}. At the $m$th stage,
if $L$ binary digits have already been assigned to each coordinate,
choose a block of length $N\ge m(L+1)$, starting at $L=0$. No choice
of threshold enters this schedule.

In a coordinate with allowance $l$ the first $l$ digits of the block
are free and the rest are zero. Give $X_1,\ldots,X_{H-1},Y_1,\ldots,Y_j$
allowance $N$. There remain
$$
w=\lceil a(L+N)\rceil-\lceil aL\rceil-(H-1+j)N
$$
free digits, with $0\le w\le2N$ and $|w-pN|<1$.
Assign to $X_H,Y_{j+1}$ respectively the allowances
$\min(w,N),(w-N)_+$ in the first mode and
$\lfloor w/2\rfloor,\lceil w/2\rceil$ in the second.
All other allowances are zero.

Let $K$ be the compact image of all such binary sequences and $\mu$ the
image of independent fair free digits. If $l_\nu$ are the allowances,
the negative logarithm of the probability of any occupied prefix
at relative depth $i\le N$ is
$$
\lceil aL\rceil+\sum_\nu\min(i,l_\nu)
\ge (1-i/N)\lceil aL\rceil+(i/N)\lceil a(L+N)\rceil
\ge a(L+i).
$$
The first inequality is concavity in $i$ between the two endpoints of
the block. A ball of radius $2^{-(L+i)}$ meets a bounded number of the
closed prefix cubes, even at points admitting two binary expansions.
Thus $\mu(B(x,\rho))\le C_n\rho^a$. The mass distribution principle
gives $\HH^a(K)>0$ and lower box dimension at least $a$. The
$2^{\lceil a(L+N)\rceil}$ prefix cubes at each block endpoint give both
$\HH^a(K)<\infty$ and the reverse lower box bound.

\subsection{Directions selected after the construction}

Now fix $k$ and $v\in[c,b)$. Allow the $kd-H(k-j)$ entries of $B$
outside the rectangle of Section~\ref{sec:grids} to vary freely in $[0,1]$.
If $\theta\le\xi$, set the entire rectangle equal to zero. In the first
mode for this triple, $Y_{j+1}$ has allowance
$(w-N)_+\le(p-1)_+N+1\le\theta N+1$. In each parent cube subtract the
projection of its corner and normalize the cube to unit size. The first
$j$ output coordinates are bounded and the next one has at most
$2^{\theta N+1}$ values from the current block. The remaining digits
contribute $O_n(2^{-N})$ to every coordinate. Hence $O_n(2^{vN})$
cells suffice in the normalized image.

For $\beta=\theta-\xi>0$ set all entries of the rectangle to zero
except $B_{j+1,H}=u$. At the lengths $N_i$ of the second-mode blocks
for this triple require $u$ to be within $r_i=2^{-N_i-4}$ of a fraction
of denominator at most $Q_i=\lfloor2^{\beta N_i/2}\rfloor$ for all
sufficiently large $i$. As in the first mode, we subtract the parent
corner using the true slope before normalizing. In a second-mode block
the denominators of both active coordinates divide $2^{\lceil w/2\rceil}$.
Replacing $u$ in the normalized image by the approximating fraction
moves points by $O(2^{-N_i})$. Clearing denominators as in
Section~\ref{sec:grids} gives
$$
O(Q_i2^{\lceil w/2\rceil})=O(2^{(\beta+p)N_i/2})=O(2^{\theta N_i})
$$
cells in the extra coordinate. In both modes the full image at depth
$L+N$ needs at most $C_n2^{\lceil aL\rceil+vN}$ cells along the selected
stages. Since $L/N\to0$, this gives $\dd P_BK\le v$.

It remains to count the admissible slopes in the second mode. Let
$\mu_{\rm Mob}$ be the M\"obius function and $\zeta$ the Riemann zeta
function. For an interval in $[0,1]$ of length $\lambda$, the number
of reduced fractions with denominator at most $Q$ is
$$
\sum_{l\le Q}\mu_{\rm Mob}(l)
\left(\lambda\sum_{q\le Q/l}q+O(Q/l)\right)
=\frac{\lambda Q^2}{2\zeta(2)}+O(Q\log(2Q))
$$
by M\"obius inversion. Here the inner count follows by factoring out the
common divisor $l$ of numerator and denominator, and
$\sum_{l\ge1}\mu_{\rm Mob}(l)/l^2=1/\zeta(2)$. The block growth implies
$N_{i-1}/N_i\to0$. Since $0<\beta<1$, we obtain
$r_{i-1}Q_i/\log(2Q_i)\to\infty$ and $r_iQ_i^2\to0$.
Starting sufficiently late, retain the intervals of radius $r_i$
centered at all these fractions in the middle half of each parent,
starting with $[0,1]$. Each parent has at least $c_1r_{i-1}Q_i^2$
children, with $r_{i-1}$ replaced by a constant initially. Divide its
mass equally among them. Each child has mass at most
$C/(r_{i-1}Q_i^2)=2^{-\beta N_i+o(N_i)}\lesssim_\alpha r_i^\alpha$
for every $0<\alpha<\beta$. To control intermediate scales, take an
interval of length $r_i\le\lambda\le r_{i-1}$. It meets only boundedly
many parents. If $\lambda\le Q_i^{-2}$, separation limits the number of
children it meets to a constant, so its mass is $O_\alpha(r_i^\alpha)$.
Otherwise it meets $O(\lambda Q_i^2)$ children in each parent, and their
combined mass is at most
$$
C_\alpha r_{i-1}^\alpha\frac{\lambda Q_i^2}{r_{i-1}Q_i^2}
\le C_\alpha\lambda^\alpha.
$$
Taking the product with Lebesgue measure on the free entries gives
dimension at least $kd-H(k-j)+\alpha$. Let $\alpha\uparrow\beta$.
In the first mode the free entries alone give the required dimension.
Thus \eqref{eq:closed} holds for the same $K$ at every threshold and rank.
This proves Theorems~\ref{thm:closed} and~\ref{thm:universal}.

\section{Restriction of matrices and families of planes}\label{sec:charts}
\subsection{A Fourier estimate for restriction}
In the rest of the paper we prove Theorem~\ref{thm:four} without
\eqref{eq:PW}. We first quantify how much dimension a compact matrix
family retains on restricting the domain to a generic hyperplane. For
a $q\times p$ matrix, the kernel of $B\mapsto B|_{u^\perp}$ has dimension
$q$. Averaging over $u$ improves the elementary dimension bound by one
until the target dimension is reached.

\begin{lemma}\label{lem:restriction}
Let $p\ge2$, $q\ge1$, and let $\Mat\subseteq\R^{q\times p}$ be compact
of dimension $t$. For almost every unit vector $u\in\R^p$,
\begin{equation}\label{eq:resdim}
\dd\{B|_{u^\perp}:B\in\Mat\}\ge \min\{q(p-1),t-q+1\}.
\end{equation}
\end{lemma}

\begin{proof}
Write $M=qp$ and $m=q(p-1)$. If the right side is positive, choose
$$
0<w<\min\{m,t-q+1\},\quad w+q-1<\sigma<\min\{t,M-1\}.
$$
Indeed $w+q-1<M-1$ since $w<m$. Choose a probability $\mu$ on $\Mat$
with finite $\sigma$-energy. Extend each restriction by zero along $u$.
This identifies the restriction isometrically with $B(I-uu^\top)$,
the orthogonal projection of $B$ onto the $m$-dimensional space
$S_u=\{Y\in\R^{q\times p}:Yu=0\}$. The Fourier transform of the
pushforward, computed on $S_u$, is $\widehat\mu|_{S_u}$.

Let $\psi$ be a smooth compactly supported function equal to one on a
neighborhood of $\Mat$. The identity
$\widehat\mu=\widehat\psi*\widehat\mu$ and Cauchy--Schwarz with weight
$|\widehat\psi|$ give, for any $N>0$,
$$
|\widehat\mu(Y)|^2\lesssim_N
\int_{\R^M}|\widehat\mu(X)|^2(1+|X-Y|)^{-N}\,dX.
$$
Integrate over $Y\in S_u$, $R\le |Y|\le2R$, with $R\ge1$. For
$R/2\le |X|\le4R$ the distance from $X$ to $S_u$ is $|Xu|$. Integrating
the kernel on the entire plane gives at most $C_N(1+|Xu|)^{m-N}$ for
$N>m$, by polar coordinates around the nearest point. If $v$ is a unit
right singular vector for the largest singular value of $X$, that
singular value is at least $|X|/\sqrt{\min(p,q)}$. Thus
$|Xu|\gtrsim R|\langle u,v\rangle|$.
The spherical band $|\langle u,v\rangle|\le\rho$ has measure $O_p(\rho)$ for
$0<\rho\le1$. Decomposing into $|\langle u,v\rangle|\le R^{-1}$
and the successive dyadic bands gives
$$
\int_{S^{p-1}}(1+|Xu|)^{-2}\,du
\lesssim R^{-1}\left(1+\sum_{j\ge0}2^{-j}\right)\lesssim R^{-1}.
$$
For $X$ outside this enlarged annulus, $|X-Y|\gtrsim R+|X|$.
Since $|\widehat\mu|\le1$, this part contributes at most
$C_N R^{m+M-N}$. Taking $N>12M+2$ and using \eqref{eq:energy}, we obtain
$$
\int_{S^{p-1}}\int_{\substack{Y\in S_u\\R\le|Y|\le2R}}
|\widehat\mu(Y)|^2\,d\HH^m(Y)\,du
\lesssim R^{M-\sigma-1}I_\sigma(\mu)+R^{-10M}.
$$
The first term uses
$\int_{R/2\le |X|\le4R}|\widehat\mu(X)|^2\,dX
\lesssim R^{M-\sigma} I_\sigma(\mu)$.
After multiplication by $R^{w-m}$ the dyadic series converges since
$w-m+M-\sigma-1=w+q-1-\sigma<0$. The integral near zero is finite
because $w>0$. Tonelli's theorem and \eqref{eq:energy} on $S_u$
give finite $w$-energy of the image measure almost surely. Let $w$
increase to the right side of \eqref{eq:resdim} along a countable sequence.
\end{proof}

\subsection{Two operations on the Grassmannian}
\begin{proposition}\label{prop:lower}
Let $\Fam\subseteq G(n,k)$ be compact of dimension $t$. For almost every
hyperplane $W\in G(n,n-1)$ the following estimates hold whenever the
respective rank conditions are satisfied.
\begin{align}
\dd\{V\cap W:V\in\Fam,\ \dim(V\cap W)=k-1\}
&\ge\min\{(k-1)d,t-d+1\},\quad k\ge2,
\label{eq:intersect}\\
\dd\{\pi_W V:V\in\Fam,\ \dim(\pi_W V)=k\}
&\ge\min\{k(d-1),t-k+1\},\quad d\ge2.
\label{eq:project}
\end{align}
\end{proposition}

\begin{proof}
If $t=0$ the first assertion is trivial. Otherwise fix $0<t'<t$ and a
Frostman probability on $\Fam$ of exponent greater than $t'$. For fixed $V$,
the projection $\pi_H|_V$ is invertible for almost every $H\in G(n,k)$.
Indeed a random orthonormal frame can be obtained by orthonormalizing
independent standard Gaussian vectors, for which singularity of the
matrix of projected columns is a nontrivial polynomial condition.
Fubini's theorem gives, for almost every $H$, a full mass subfamily
of graphs over $H$. Imposing a sufficiently large bound on the norm
of the graph matrix gives a compact subfamily of positive mass, hence
of dimension greater than $t'$.

Identify $H$ with $\R^k$ and $H^\perp$ with $\R^d$ by orthonormal bases.
The graph map and its inverse are bi-Lipschitz on this bounded chart.
In fact for a graph matrix $B$, the upper left and lower left blocks of
the orthogonal projection are $(I+B^\top B)^{-1}$ and
$B(I+B^\top B)^{-1}$, respectively. These formulas recover $B$
with bounded Lipschitz constant when $\|B\|$ is bounded. The full
projection is obtained by multiplying the column of these blocks by
$(I,B^\top)$.

Conditional on $H$, choose a uniform unit vector $u\in H$ and take
$W=u^\perp$ in $\R^n$. Intersecting a graph with $W$ restricts
its domain to $H\cap W$. Applying Lemma~\ref{lem:restriction} with
$p=k$, $q=d$ gives \eqref{eq:intersect} with $t'$ in place of $t$
for almost every such $u$. The marginal law of $W$ is uniform by
rotation invariance.

For measurability, impose $\|\pi_V\pi_{W^\perp}\|\ge 1/j$ for each
positive integer $j$ in turn. This gives a compact incidence set on
which $(V,W)\mapsto V\cap W$ is continuous. Its image under
$(V,W)\mapsto(W,V\cap W)$ is compact, so the sections in $W$
form an upper semicontinuous family of compact sets. The dimension
of the sections is Borel measurable by testing Hausdorff covers by finite
families of balls from a countable base, with arbitrarily small diameters
and costs. Taking the countable union in $j$ gives the dimension in
\eqref{eq:intersect} as a countable supremum. This justifies the use
of Fubini. Now let $t'\uparrow t$ along a sequence.

To obtain \eqref{eq:project} apply \eqref{eq:intersect} to
$\{V^\perp:V\in\Fam\}$, interchanging $k$ and $d$.
Inside $W$, the orthogonal complement of $\pi_W V$ is $V^\perp\cap W$.
Taking complements preserves dimension and gives the stated rank condition.
\end{proof}

\section{Planes contained in a hyperplane}\label{sec:flags}
When $r=\ell=1$, one has $s>k-1$ and $a-1<s$. Neither projecting
onto a $(k-1)$-plane nor slicing the point set at fixed threshold
gives an admissible induction step. We instead study the incidence
$V\subseteq W$. The case $k=1$ of the next proposition will also
be applied to the normal lines of hyperplanes.

\begin{proposition}\label{prop:flag}
Let $k\ge1$, $d\ge2$, and let $\Fam\subseteq G(k+d,k)$ be compact
of dimension $t$. If
\begin{equation}\label{eq:w}
(k-1)(d-1)<w<t-k,
\end{equation}
then for a set of hyperplanes $W$ of positive measure,
$$
\dd\{V\in\Fam:V\subseteq W\}\ge w.
$$
\end{proposition}

\begin{proof}
Use a countable cover by bounded compact graph charts for $V^\perp$
and restrict $\Fam$ to a compact part of dimension greater than $k+w$
in one such chart. In suitable orthogonal coordinates on
$\R^d\times\R^k$, write
$$
V^\perp=\{(z,y,zb+By):z\in\R,\ y\in\R^{d-1}\},
\quad b\in\R^k,\quad B\in\R^{k\times(d-1)}.
$$
Choose a probability $\mu$ on the compact parameter set with
$I_{k+w}(\mu)<\infty$. Write $m=k(d-1)$ and $\eta=m-w$.
By \eqref{eq:w} and $t\le k+m$ we have $0<\eta<d-1$.
For $|y|\le1$ define $P_y(b,B)=b+By$. The constraint
$P_y(b,B)=u$ is equivalent to $V\subseteq(1,y,u)^\perp$.

Let $\phi_\epsilon$ be a smooth, nonnegative, compactly supported
approximate identity on $\R^k$, obtained by dilation of a fixed function
of integral one. For $u\in\R^k$ define the measure on $\R^m$
$$
\int f(B)\,d\mu_{y,u}^{\epsilon}(B)
=\int f(B)\phi_\epsilon(P_y(b,B)-u)\,d\mu(b,B).
$$
For fixed $y,Z$ the function $u\mapsto\widehat{\mu_{y,u}^{\epsilon}}(Z)$
is bounded and compactly supported, and its Fourier transform is
$\widehat\phi(-\epsilon\xi)\widehat\mu(\xi,Z+\xi y^\top)$ by Fubini.
Use \eqref{eq:energy} in the matrix coordinates, Plancherel in $u$,
and translation in $Z$ to obtain
\begin{equation}\label{eq:slice}
\begin{aligned}
\int_{|y|\le1}\int_{\R^k} I_w(\mu_{y,u}^{\epsilon})\,du\,dy
&\lesssim\int_{\R^k}\int_{\R^m}|\widehat\mu(\xi,Z)|^2
\int_{|y|\le1}|Z-\xi y^\top|^{-\eta}\,dy\,dZ\,d\xi\\
&\lesssim I_{k+w}(\mu).
\end{aligned}
\end{equation}
The first estimate uses $|\widehat\phi|\le1$ and nonnegativity to
interchange the resulting integrals. To verify the second, if
$|Z|>2|\xi|$ then the inner integral is $O(|Z|^{-\eta})$. Otherwise,
for $\xi\ne0$, project $Z$ onto the range of $y\mapsto\xi y^\top$.
This map scales lengths by $|\xi|$. Discarding the perpendicular
component of $Z$ gives an upper bound
$$
|\xi|^{-\eta}\sup_{z\in\R^{d-1}}\int_{|y|\le1}|z-y|^{-\eta}\,dy
\lesssim|\xi|^{-\eta},
$$
since $\eta<d-1$. Together the bounds give the energy weight in
dimension $k+m$ because $k+w-(k+m)=-\eta$.

Let $M_\epsilon(y,u)$ be the mass of $\mu_{y,u}^\epsilon$. The matrix
supports lie in a common compact set of diameter at most $C$ for some
$C\ge1$, whence $M_\epsilon^2\le C^w I_w(\mu_{y,u}^\epsilon)$. By
\eqref{eq:slice} these masses are bounded in $L^2(dy\,du)$ on
$|y|\le1$. Against continuous compactly supported test functions,
$M_\epsilon(y,u)\,dy\,du$ converges to the pushforward of
$\mathbf1_{\{|y|\le1\}}\,dy\,d\mu(b,B)$ under
$(y,b,B)\mapsto (y,P_y(b,B))$. This follows by integrating the
approximate identity in $u$ and using bounded convergence. By weak
compactness in $L^2$ the pushforward has a density $h$ in $L^2$.
Its total mass is positive. Testing on products with a countable
determining class in $u$ identifies $h(y,\cdot)$ as the density of
$(P_y)_*\mu$ for almost every $y$. Differentiation in $u$ now gives
$M_\epsilon(y,u)\to h(y,u)$ almost everywhere.

Take a fixed sequence $\epsilon_j\downarrow0$. By Fatou's lemma,
the lower limit of the energies along this sequence is finite almost
everywhere. For almost every point with $h(y,u)>0$, choose a subsequence
with bounded energies and then a weakly convergent subsequence of the
measures on the fixed compact set. The limit is nonzero and has finite
$w$-energy by lower semicontinuity. Its support lies in
$$
\{B:(u-By,B)\in\spt\mu\}.
$$
Indeed any point outside this set has a neighborhood disjoint from the
supports of the approximating slices for all sufficiently small
$\epsilon$, by compactness and the shrinking support of $\phi_\epsilon$.
The map $B\mapsto(u-By,B)$ is bi-Lipschitz onto this graph.
Consequently the family in the proposition has dimension at least $w$
for $W=(1,y,u)^\perp$. This parameterization of hyperplanes is a smooth
chart with positive measure density, which proves the assertion.
\end{proof}

\section{An independent bound by induction on dimension}\label{sec:induction}
\subsection{Reductions}
We include the two end ranks in the induction. The reductions there
follow the projection and slicing method of \cite[Section~3]{Cholak}.
We keep track of the strict inequality under slicing.

Replace an analytic $A$ by a countable union of compact subsets whose
dimensions increase to $a$. This preserves dimension and can only enlarge
$E_s(A)$ \cite[Remark~3.7]{Cholak}. We use here and below the compact
subset theorem for analytic sets \cite{Mat95}, which in particular
provides a compact subset $K\subseteq A$ with
$0<\HH^\tau(K)<\infty$ for each $0<\tau<a$.
For each compact piece $K$ the map $V\mapsto\pi_VK$ is continuous in the
Hausdorff metric. The finite open cover test of
Proposition~\ref{prop:lower} shows that $\HH^\alpha(\pi_VK)=0$ is a
Borel condition. Take the intersection over the pieces, then the union over
rational $\alpha\in(0,s)$. This gives the Borel set $E_s(A)$ for the
replacement. If its dimension exceeds a given number, we may thus select
a compact subfamily with dimension still above that number.

We also have, for all sufficiently large $j_0$,
$$
E_s(A)=\bigcup_{j\ge j_0} E_{s-1/j}(A).
$$
For these smaller thresholds the integers $r,\ell$ in \eqref{eq:params}
remain unchanged if $j_0$ is large enough. The new last parameter is
$\max(0,\gamma-2/j)<1$ and the range \eqref{eq:range} still holds.
Consequently countable stability reduces each upper bound to the case
$s<\min(a,k)$ and $\gamma<1$. We do this at each dimension, using the
full result at the preceding dimension.

We record the precise form of slicing needed twice below. If
$1<\tau<n$ and $K\subseteq\R^n$ is compact with $0<\HH^\tau(K)<\infty$,
then for almost every hyperplane $W$ the set of $u\in W^\perp$ with
$$
\dd(K\cap(W+u))=\tau-1
$$
has positive length. Indeed, Mattila's theorem \cite[Theorem~6.6]{Mat75}
gives this equality at $u=\pi_{W^\perp}x$ for $\HH^\tau$-almost every
$x\in K$ and almost every $W$. Choose a $\tau$-Frostman probability
$\rho$ on $K$. It is absolutely continuous with respect to $\HH^\tau$
and $I_1(\rho)<\infty$. Polar coordinates and \eqref{eq:energy} give
$$
\int_{S^{n-1}}\int_{\R}|\widehat\rho(tv)|^2\,dt\,dv
=C_n I_1(\rho)<\infty .
$$
Thus almost every projection onto a normal line has an $L^2$ density
by Plancherel, so a set of full projected mass has positive length.
The sections of $K$ are compact and satisfy the same Borel dimension
test as above. This proves the assertion about translates.

\subsection{Induction on the ambient dimension}
Write $U=kd-r-\ell+1+\gamma$. The second expression in \eqref{eq:upper}
follows from $\{a-s\}+\{k-s\}=a+k-2s-r-\ell+2$.
For $n=2$ we have $U=\max(0,2s-a)$ and the assertion follows from
Ren and Wang \cite[Theorem~1.2]{RW}, since the replacement set is Borel.
Let $n\ge3$ and suppose \eqref{eq:upper} holds in dimension $n-1$ for
all ranks. If it fails in dimension $n$, make the preceding reductions
and choose a compact $\Fam\subseteq E_s(A)$ with $t=\dd\Fam>U$.

\medskip
\noindent\textit{Case $\ell\ge2$.}
Here $s\le k-1$ and $a<s+d\le n-1$.
Choose a hyperplane $W$ satisfying \eqref{eq:intersect} and
$\dd\pi_W A=a$, which hold simultaneously almost surely.
For $V\in\Fam$ with $\dim(V\cap W)=k-1$,
$$
\pi_{V\cap W}\pi_W A=\pi_{V\cap W}\pi_V A,\quad
\dd\pi_{V\cap W}\pi_W A<s .
$$
In $W$ the new rank and corank are $k-1,d$ and the parameters
are $r,\ell-1,\gamma$. The set $\pi_W A$ is analytic and the
threshold is admissible. Hence induction bounds the dimension
of this intersection family by
$$
U'=U-d+1 < t-d+1 .
$$
Also $U'<(k-1)d$ because $r\ge1$, $\ell-1\ge1$ and $\gamma<1$.
This contradicts \eqref{eq:intersect}.

\medskip
\noindent\textit{Case $\ell=1$ and $r\ge2$.}
Here $k-1<s\le k$ and $a\ge s+1$.
Choose $\epsilon>0$ sufficiently small that $s-\epsilon>k-1$
and $\dd E_{s-\epsilon}(A)>U$. We may choose $\Fam$ anew inside
this smaller exceptional set, again with $t>U$. Choose a compact
$K\subseteq A$ with $0<\HH^{a-\epsilon}(K)<\infty$. We may take
$a-\epsilon>1$. By the slicing assertion choose a hyperplane $W$
satisfying \eqref{eq:project} and a translate $W+u$ for which
$$
A'=(K\cap(W+u))-u,\quad \dd A'=a-\epsilon-1 .
$$
For $V\in\Fam$ with
$\dim\pi_W V=k$, write $V'=\pi_W V$. The maps $\pi_V|_W$ and
$\pi_{V'}|_W$ have the same kernel $W\cap V^\perp$, so their images
are related by a linear isomorphism. Hence
$$
\dd\pi_{V'} A'=\dd\pi_V(K\cap(W+u))<s-\epsilon .
$$
Use induction in $W$ at rank $k$, corank $d-1$, with dimension
$a-\epsilon-1$ and threshold $s-\epsilon$. Their difference
$a-s-1$ belongs to $[0,d-1)$ and the new parameters are
$r-1,1,\gamma'$ with $\gamma'\le\gamma$.
The resulting upper bound is at most $U-k+1<t-k+1$, and it is
strictly less than $k(d-1)$ since $r-1\ge1$ and $\gamma'<1$.
This contradicts \eqref{eq:project}.

\medskip
\noindent\textit{Case $r=\ell=1$ and $d\ge2$.}
Here $a<s+1\le k+1\le n-1$ and $t>D-1+\gamma$.
Choose
$$
D-k-1+\gamma<w<t-k .
$$
The lower endpoint is at least $(k-1)(d-1)$ because
$D-k-1-(k-1)(d-1)=d-2$. Proposition~\ref{prop:flag} gives a positive
measure set of $W$ with a subfamily of dimension at least $w$ contained
in $W$. Choose one with $\dd\pi_W A=a$. For each of these $V$,
$\pi_V\pi_W A=\pi_V A$. Since $a-s<1\le d-1$, induction in $W$
applies with the same $a,s,r,\ell,\gamma$ and corank $d-1$.
It gives the upper bound $D-k-1+\gamma<w$, a contradiction.

\medskip
\noindent\textit{Case $r=\ell=1$ and $d=1$.}
Here $k=n-1\ge2$ and $s>k-1$. Choose $\epsilon>0$ small enough that
$s-\epsilon>k-1$ and $\dd E_{s-\epsilon}(A)>U=k-1+\gamma$. As before
choose $\Fam$ compact inside this smaller exceptional family with $t>U$
and $K\subseteq A$ compact with $0<\HH^{a-\epsilon}(K)<\infty$.
Choose $k-2+\gamma<w<t-1$. Apply Proposition~\ref{prop:flag} to the
family of normal lines $\{V^\perp:V\in\Fam\}$, with ranks $1,k$ in
place of $k,d$. For a positive measure set of hyperplanes $W$ the family
$$
\Fam_W=\{V\in\Fam:W^\perp\subseteq V\}
$$
has dimension at least $w$. Fix such a $W$ for which a positive length
set of translates cuts $K$ in dimension $a-\epsilon-1$. Fix also a
Frostman probability $\lambda$ on $\Fam_W$ of exponent
$w'\in(k-2+\gamma,w)$.

For $V\in\Fam_W$ the projection $\pi_V$ preserves the $W^\perp$
coordinate. Thus for $u\in W^\perp$,
$$
\pi_V(K\cap(W+u))=(\pi_V K)\cap(W+u).
$$
For fixed $V$, choose $q$ with
$\max(1,\dd\pi_V K)<q<s-\epsilon$. Almost every section on the
right has dimension at most $q-1$. To see this, cover $\pi_V K$ by
balls of radii at most $2^{-j}$ whose $q$th powers sum to less than
$2^{-j}$. A ball of radius $R$ meets sections in an interval of
parameters of length at most $2R$. Integrating the resulting
$(q-1)$-dimensional covering costs gives $O_q(2^{-j})$. Summability
in $j$ implies zero $(q-1)$-dimensional Hausdorff measure for almost
every section. In particular the section dimension is strictly below
$s-\epsilon-1$.

The compact sections on the right depend upper semicontinuously on
$(V,u)$ on bounded parameter sets, by compactness of $K$. Their dimensions
are Borel by the finite cover test. Fubini's theorem therefore gives
one $u$ with $\dd A'=a-\epsilon-1$ for $A'=(K\cap(W+u))-u$ and
$$
\dd\pi_{V\cap W} A'<s-\epsilon-1
\quad\text{for $\lambda$-almost every }V.
$$
Here $\pi_{V\cap W}=\pi_V-\pi_{W^\perp}$, so $V\mapsto V\cap W$ preserves
the projection metric on $\Fam_W$. The resulting exceptional family in
$W$ has dimension at least $w'$. The new rank and corank are $k-1,1$.
The differences determining the parameters are $a-s$ and $k-s+\epsilon$,
both in $[0,1)$. Induction bounds this family by
$k-2+\max(0,\gamma-\epsilon)<w'$, a contradiction.

This proves \eqref{eq:upper}. When $r=1$ or $\ell=1$ its right side equals
$S(a,s)$, so the lower bound of \cite{Cholak}, also proved in
Section~\ref{sec:one}, gives \eqref{eq:exact}.

\section{Two further sharp ranges}\label{sec:unions}
\subsection{From families of planes to families of lines}
For $\mathcal B\subseteq G(n,h)$ write
$$
\mathcal L(\mathcal B)=\{L\in G(n,1):L\subseteq V
\text{ for some }V\in\mathcal B\}.
$$
We need the following consequence of Gan's theorem \cite{GanUnion}
on the dimension of unions of affine planes.

\begin{lemma}\label{lem:lines}
Let $1\le h<n$, let $0\le j<n-h$ be an integer and let $0\le\gamma<1$.
If $\mathcal B\subseteq G(n,h)$ is compact with
$\dd\mathcal B>hj+\gamma$, then
$$
\dd\mathcal L(\mathcal B)>h-1+j+\gamma .
$$
\end{lemma}

\begin{proof}
For $h=1$ there is nothing to prove. Suppose $h\ge2$. On the open
chart $V\not\subseteq\{x_i=0\}$ identify $V$ with its intersection
with $\{x_i=1\}$, an affine $(h-1)$-plane in $\R^{n-1}$. Its linear span
in $\R^n$ recovers $V$. These smooth inverse maps are bi-Lipschitz on
a countable cover by compact chart pieces. The same identification
takes lines transverse to $\{x_i=0\}$ to points of the affine chart.

Since the $n$ charts cover $G(n,h)$, in at least one chart we obtain
a family of affine planes of dimension greater than $hj+\gamma$.
Choose $\gamma<\beta<1$ with $hj+\beta$ still below this dimension,
and take a compact subfamily of dimension $hj+\beta$ by the compact
subset theorem. A common dilation, which preserves both dimensions,
makes all planes meet the open ball of radius $1/2$ about zero. In
Gan's union theorem \cite{GanUnion} the plane dimension is $h-1$,
the intermediate integer is $h-1+j$, and the ambient dimension is $n-1$.
Indeed $1\le h-1\le h-1+j<n-1$ and
$hj+\beta=((h-1)+1)((h-1+j)-(h-1))+\beta$.
The union thus has dimension at least $h-1+j+\beta$. Its points
correspond to lines in $\mathcal L(\mathcal B)$ before the dilation,
giving the desired strict inequality.
\end{proof}

\subsection{Applying the line and hyperplane bounds}
As in Section~\ref{sec:induction}, we may suppose $\gamma<1$.
Let $\ell=k$, so $s\le1$. For every $L\subseteq V\in E_s(A)$ with
$\dim L=1$ one has $\pi_LA=\pi_L\pi_VA$, and hence $\dd\pi_L A<s$.
The line case of \eqref{eq:upper}, with parameters $r,1,\gamma$,
bounds the dimension of these lines by $n-1-r+\gamma$.
If a compact
$\Fam\subseteq E_s(A)$ had dimension greater than $k(d-r)+\gamma$,
Lemma~\ref{lem:lines} with $h=k$, $j=d-r$ would give
$$
\dd\mathcal L(\Fam)>k-1+d-r+\gamma=n-1-r+\gamma ,
$$
a contradiction.

Finally let $r=d$, so $d-1\le a-s<d$. If $V\in E_s(A)$ and
$L\subseteq V^\perp$ is a line, then
$$
\pi_{L^\perp}A\subseteq\pi_V A+(L^\perp\cap V^\perp),
\quad \dd\pi_{L^\perp}A<s+d-1 .
$$
Here the second summand is a Euclidean space of dimension $d-1$
orthogonal to $V$, so taking the product adds $d-1$ to the dimension.
The threshold $s+d-1$ is at most $\min(a,n-1)$ and exceeds $a-1$
because $0\le a-s-d+1<1$. Applying \eqref{eq:upper} for hyperplanes
with parameters $1,\ell,\gamma$ bounds the dimension of the possible
$L$ by $n-1-\ell+\gamma$.
If a compact $\Fam\subseteq E_s(A)$ had dimension greater than
$d(k-\ell)+\gamma$, its orthogonal complement family would have
the same dimension. Lemma~\ref{lem:lines} with $h=d$, $j=k-\ell$
would give a family of lines of dimension strictly greater than
$d-1+k-\ell+\gamma$, a contradiction. In both cases the upper bound
equals $S_{n,k}(a,s)$, completing the proof of Theorem~\ref{thm:four}.

\par\medskip
\Needspace{10\baselineskip}
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}